\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,microtype}
\usepackage[letterpaper,hmargin=1.2in,vmargin=1.12in,includehead]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,67,103}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Korenblum's constant exceeds 0.616},
  pdfauthor={Yao Xu},pdfsubject={Bergman spaces and the maximum principle},
  pdfcreator={},pdfproducer={}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\ifdefined\pdfomitinfodict
  \makeatletter
  \immediate\pdfobj{<< /Title(\@pdftitle) /Author(\@pdfauthor) /Subject(\@pdfsubject) >>}
  \pdftrailer{/Info \the\pdflastobj\space 0 R}
  \makeatother
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\D}{\mathbb D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cW}{\mathcal W}
\newcommand{\cT}{\mathcal T}
\newcommand{\tr}{\mathrm{tr}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{#1}}

\begin{document}
\title[Korenblum's constant exceeds 0.616]{Korenblum's constant exceeds 0.616}
\author{Yao Xu}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}.
This paper is distributed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International License}.}
\date{}

\begin{abstract}
Korenblum's constant $c_2$ is the supremum of the radii $r$ such that,
for all functions $f,g$ in the Bergman space $A^2$ of the unit disk,
$|f|\le|g|$ on the annulus $r<|z|<1$ implies
$\|f\|_{A^2}\le\|g\|_{A^2}$. We prove $c_2>0.616$. The strongest
earlier claimed lower bounds, both unrefereed and computer-assisted, are
$0.5275571$ (December 2026) and $0.603$ (3~January 2027); examples of
Wang show $c_2<0.6779$. At the radius $0.616$ we also bound the norm difference
from below by an explicit weighted quantity that vanishes only when
$f$ is a unimodular multiple of $g$.
The recent lower bounds up to $0.5275571$ rest on inequalities that are linear in the
squared moduli of the Taylor coefficients. We use two properties of the
matrix of coefficient products $g_i\overline{g_j}-f_i\overline{f_j}$: it
is the difference of two positive matrices of rank at most one, and its
convolution with an annular Hardy kernel is positive semidefinite. Each
property gives constraints that are quadratic in the entries of the
matrix. A certificate that combines them on the diagonal and the first
ten off-diagonals is checked in interval arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

Give the unit disk $\D$ normalized area measure $dA=dx\,dy/\pi$.
The Bergman space $A^2=A^2(\D)$ consists of the holomorphic functions
$f$ on $\D$ with
\[
  \|f\|^2=\int_{\D}|f|^2\,dA<\infty.
\]
Call $r\in(0,1)$ \emph{admissible} if every pair $f,g\in A^2$ satisfies
\begin{equation}\label{eq:comparison}
  |f(z)|\le |g(z)|\quad(r<|z|<1)
  \qquad\Longrightarrow\qquad \|f\|\le\|g\|.
\end{equation}
Admissibility passes to smaller radii, and \emph{Korenblum's constant}
$c_2$ is the supremum of the admissible radii. Korenblum~\cite{Korenblum}
asked whether a positive admissible radius exists, that is, whether
domination near the boundary controls the Bergman norm as it controls
the norm of the Hardy space.

\begin{theorem}\label{thm:main}
Some radius greater than $77/125$ is admissible; hence $c_2>0.616$.
If $f,g\in A^2$ are linearly independent and $|f|\le|g|$ on
$77/125<|z|<1$, then $\|f\|<\|g\|$.
\end{theorem}

The proof also gives a quantitative form of the comparison. Write
\[
 \|h\|_*^2=\int_{\D}|h(z)|^2\log\frac1{|z|^2}\,dA(z),
\]
and let $\pair{\cdot}{\cdot}_*$ be the corresponding inner product.

\begin{theorem}\label{thm:quant}
Let $f,g\in A^2$ satisfy $|f|\le|g|$ on $77/125<|z|<1$. Then
\begin{equation}\label{eq:quant}
 \|g\|^2-\|f\|^2\ \ge\ 10^{-12}
 \inf_{|u|<1}\frac{\|g-u f\|_*^2+\|f-\bar u g\|_*^2}{1-|u|^2},
\end{equation}
and the infimum equals
$\big((\|g\|_*^2+\|f\|_*^2)^2-4|\pair gf_*|^2\big)^{1/2}$.
\end{theorem}

For $|u|<1$ the pair $\big(g-uf,\,f-\bar ug\big)/\sqrt{1-|u|^2}$
has the same pointwise difference of squared moduli as $(g,f)$, so
it again satisfies the hypothesis, with the same norm difference.
The right side of~\eqref{eq:quant} vanishes only when $f=\zeta g$ with
$|\zeta|=1$, so Theorem~\ref{thm:quant} contains the strict comparison
of Theorem~\ref{thm:main} at the radius $77/125$. The weight $\log(1/|z|^2)$ is comparable to
$1-|z|^2$ near the boundary, and no weight $(1-|z|^2)^\alpha$ with
$-1<\alpha<1$ can replace it (Proposition~\ref{prop:sharp}).

\subsection*{Earlier work}
Korenblum, O'Neil, Richards and Zhu~\cite{KORZ} proved the
comparison~\eqref{eq:comparison} when $f$ or $g$ is a monomial.
Hayman~\cite{Hayman} proved that $0.04$ is admissible.
Wang obtained the lower bounds $0.25018$, $0.28185$ and $0.3554$
\cite{Wang06,Wang11,Wang25}, and the upper bound
$c_2<0.6778995$ \cite{Wang08} from the pairs $f=(a+z^m)h$,
$g=z(1+az^m)h$. Hu~\cite[Theorem~1.1]{Hu} showed that
$0.6778994229\ldots$ is the sharp radius for the pairs $f=\varphi h$,
$g=zh$ with $\|\varphi\|_\infty\le1$ and $\varphi-\varphi(0)$
vanishing to order $10$ at the origin, a class that contains Wang's
examples with $m=10$.

Wikstr\"om~\cite{WikMom} recast the comparison as a positive moment
problem and proved $c_2\ge0.4263$. Pinho, Patankar and Kirschenman
sharpened the geometric estimates on circles that enter this moment
criterion and reached $0.4519^*$ \cite{TaoReg}; as in Tao's registry of
optimization constants, an asterisk marks a self-archived, unrefereed
computer-assisted certificate claim. In a second paper Wikstr\"om
introduced positive kernels
from Hardy spaces on the annulus and obtained $0.52755^*$
\cite[Theorem~1.1]{WikAnn}. Refinements within his method followed,
at $0.527550005^*$, $0.5275503^*$, $0.527551^*$ and $0.5275571^*$
\cite{Tir1,Wright,Tir2,Tir3}, and formal proofs in Lean at $0.5275$
and $0.52755114$ \cite{Houlberg,Du}.
On 3~January 2027 a computer-assisted proof of $c_2\ge0.603$, also
self-archived and unrefereed, was posted in~\cite{Xhc}. It uses the
positivity of Lemma~\ref{lem:kernel} on the first six off-diagonals and
the identity
$D_{00}D_{ij}-D_{i0}D_{0j}=-(g_0f_i-f_0g_i)\overline{(g_0f_j-f_0g_j)}$
for $D_{ij}=g_i\overline{g_j}-f_i\overline{f_j}$, which expresses the
same rank condition as Lemma~\ref{lem:exterior}.
In an unrefereed preprint, Eriksson~\cite{Eriksson} proved
the comparison at $0.630$ under the additional hypothesis
$|f(0)|\le|g(0)|$.

Wikstr\"om's kernel and circle inequalities are linear in the
differences $|g_i|^2-|f_i|^2$ of the squared moduli of the Taylor
coefficients. For each $r\ge0.527558$
there is a sequence that satisfies all of Wikstr\"om's kernel and circle
inequalities and makes the norm difference negative
\cite[Proposition~7.2]{WikAnn}. Sonny \cite[Open Challenge~2]{Sonny}
posed the problem of proving a lower bound above $0.527558$ with a
phase-sensitive inequality. Both Wikstr\"om
\cite[Remark~7.3(d)]{WikAnn} and Eriksson suggested using the
off-diagonal products $g_i\overline{g_j}-f_i\overline{f_j}$. The
proof in~\cite{Xhc} and the present one both use them. Here they
enter through two families of constraints that are quadratic in these
products.

\subsection*{Outline}
Let $f_i,g_i$ be the Taylor coefficients of $f,g$ and put
$D_{ij}=g_i\overline{g_j}-f_i\overline{f_j}$. This matrix is the
difference of two positive matrices of rank at most one, so the
$2\times2$ minors on rows $\{i,h-i\}$ and columns $\{j,h-j\}$ form a
negative semidefinite matrix for each $h$
(Lemma~\ref{lem:exterior}). On the other hand, the contractive
multiplier $f/g$ of an annular Hardy space turns $D$ into a positive
semidefinite matrix $E$, a two-sided convolution of $D$ with the
reproducing kernel of that space (Lemma~\ref{lem:kernel}). Products
$E_{ij}E_{h-i,h-j}$ then also form positive semidefinite matrices.
Both families of constraints involve pairs of entries on the same
off-diagonal.

In Section~\ref{sec:inversion} we invert the convolution explicitly,
with coefficients from two infinite products. This expresses the entries
of $D$, and those of $E$ at negative indices, through the entries of $E$
at nonnegative indices, and the norm difference through the diagonal of
$E$ (Proposition~\ref{prop:weights}). Section~\ref{sec:finite}
reduces each off-diagonal to finitely many quantities, with a geometric
sum for the tail. Section~\ref{sec:certificate} combines the two
families of constraints with a table of positive definite weights into
a quadratic form whose positivity forces the norm difference to be
positive. Estimating the error of the reduction in the whole quadratic
form, rather than in each entry, preserves the cancellation between the
two families. Section~\ref{sec:verification} describes the interval
computation that verifies the certificate and Section~\ref{sec:quant}
proves Theorem~\ref{thm:quant}.

\begin{remark}\label{rem:vector}
The exterior-square constraint is what distinguishes scalar pairs.
The finite certificate in this proof uses Lemma~\ref{lem:exterior}, which
need not hold for vector-valued numerators. When $f$ takes values in $\C^2$
and $|f|$ is the Euclidean norm,
the comparison fails at every radius above $1/\sqrt3=0.5773\ldots$:
take $f=(r,z^2)/\sqrt{1+r^2}$ and $g=z$. Then
$(1+r^2)(|g|^2-|f|^2)=(|z|^2-r^2)(1-|z|^2)$, which is nonnegative on
$r<|z|<1$, while $\|g\|^2-\|f\|^2=(1-3r^2)/(6(1+r^2))$.
\end{remark}

\section{Two matrix inequalities}\label{sec:matrix}

In Sections~\ref{sec:matrix} and~\ref{sec:inversion} we fix
$0<r<1$, put $q=r^2$, choose $s$ with $q<s<1$, and set
\[
 t=\frac qs,\qquad k_i=\frac1{1+s q^i}\quad(i\in\Z).
\]
We assume $f,g\in A^2$ and $|f|\le|g|$ on the annulus
$\A=\{r<|z|<1\}$, and write
\[
 f(z)=\sum_{i\ge0}f_iz^i,\qquad g(z)=\sum_{i\ge0}g_iz^i,\qquad
 D_{ij}=g_i\overline{g_j}-f_i\overline{f_j},
\]
with $D_{ij}=0$ if $i<0$ or $j<0$. Parseval's identity on circles and
radial integration give
\begin{equation}\label{eq:norm}
 \Delta:=\|g\|^2-\|f\|^2=\sum_{i\ge0}\frac{D_{ii}}{i+1},
 \qquad \sum_{i\ge0}\frac{|f_i|^2+|g_i|^2}{i+1}<\infty .
\end{equation}

\begin{lemma}\label{lem:exterior}
For $h\ge1$ the matrix
\begin{equation}\label{eq:exterior}
 \cW_h(D)_{ij}
 =D_{ij}D_{h-i,h-j}-D_{i,h-j}D_{h-i,j},
 \qquad 0\le i,j<h/2,
\end{equation}
equals $-u u^*$ with $u_i=g_i f_{h-i}-f_i g_{h-i}$. In particular it
is negative semidefinite.
\end{lemma}

\begin{proof}
Expand the four products. The terms involving only $g$ or only $f$
cancel, and the mixed terms combine to
$-(g_if_{h-i}-f_ig_{h-i})\overline{(g_jf_{h-j}-f_jg_{h-j})}$.
\end{proof}

The entries of $\cW_h(D)$ are the $2\times2$ minors of $D$ on the
index pairs $\{i,h-i\}$, so $\cW_h(D)$ is a principal submatrix of the
exterior square of $D$.

For $i,j\in\Z$ put
\begin{equation}\label{eq:E}
 E_{ij}=\sum_{a\in\Z} k_a D_{i-a,j-a},\qquad e_i=E_{ii}.
\end{equation}
The terms with $a>\min(i,j)$ vanish, and $k_a\le q^{|a|}/s$ for
$a<0$, so the series converges absolutely by~\eqref{eq:norm}.
Equivalently, $E_{ij}$ is the coefficient of $z^i\bar w^j$ in the
kernel
$\big(g(z)\overline{g(w)}-f(z)\overline{f(w)}\big)\sum_{a}k_a(z\bar w)^a$,
which Wikstr\"om proved to be positive
\cite[Theorem~1.2 and Remark~2.1]{WikAnn}. We give the short argument
in the form we use.

\begin{lemma}\label{lem:kernel}
Every finite section $(E_{ij})_{i,j\in I}$ is positive semidefinite.
\end{lemma}

\begin{proof}
We may take $g\not\equiv0$, since otherwise $f\equiv0$. The quotient
$\omega=f/g$ extends holomorphically to $\A$, since $|f|\le|g|$ forces
$f$ to vanish at each zero of $g$ in $\A$ to at least the same order,
and $|\omega|\le1$ there. Let $\cH$ be the Hilbert space of Laurent
series $v=\sum_{a\in\Z}v_az^a$ with
$\|v\|_\cH^2=\sum_a(1+sq^a)|v_a|^2$. Its elements converge on $\A$,
and point evaluations at points of $\A$ are continuous by
Cauchy--Schwarz.

For a Laurent polynomial $v$ and $r<\varrho<1$, Parseval's identity on
$|z|=\varrho$ and $|\omega v|\le|v|$ give
$\sum_a|(\omega v)_a|^2\varrho^{2a}\le\sum_a|v_a|^2\varrho^{2a}$.
Fatou's lemma as $\varrho\uparrow1$ and as $\varrho\downarrow r$ gives
the same inequality with weights $1$ and $q^a$. Adding the first to $s$
times the second shows $\|\omega v\|_\cH\le\|v\|_\cH$. By density and
continuity of evaluations, multiplication by $\omega$ extends to a
contraction $M_\omega$ of $\cH$.

For $i\in\Z$ the functional $v\mapsto\sum_a g_{i-a}v_a$, the
coefficient of $z^i$ in $gv$, is represented by the vector $\rho_i$
with entries $k_a\overline{g_{i-a}}$, which lies in $\cH$ since
$\|\rho_i\|_\cH^2=\sum_ak_a|g_{i-a}|^2<\infty$. The coefficient of
$z^i$ in $fv=g\,(\omega v)$ is therefore $\pair{M_\omega v}{\rho_i}$,
and the same functional is represented by the vector $\sigma_i$ with
entries $k_a\overline{f_{i-a}}$. Hence $\sigma_i=M_\omega^*\rho_i$ and
$\|\sum_ic_i\sigma_i\|_\cH\le\|\sum_ic_i\rho_i\|_\cH$ for finitely
many scalars $c_i$. Since
$\pair{\rho_i}{\rho_j}-\pair{\sigma_i}{\sigma_j}=E_{ji}$, this is the
assertion.
\end{proof}

For an integer $h$ and a finite set $I\subset\Z$ the matrix
\begin{equation}\label{eq:tensor}
 \cT_{h,I}(E)=\big(E_{ij}E_{h-i,h-j}\big)_{i,j\in I}
\end{equation}
is the entrywise product of the sections of $E$ on $I$ and on $h-I$,
hence positive semidefinite by Schur's product theorem. It is a
principal submatrix of the tensor square of $E$. Both~\eqref{eq:exterior}
and~\eqref{eq:tensor} multiply pairs of entries that lie on the same
off-diagonal.

\begin{lemma}\label{lem:growth}
We have $e_i\ge0$, $|E_{ij}|^2\le e_ie_j$, $e_i=O(i+1)$ for $i\ge0$,
$e_i=O(q^{|i|})$ for $i<0$, and
$\sum_{i\ge0}e_i/(i+1)^2<\infty$.
\end{lemma}

\begin{proof}
The first two assertions follow from Lemma~\ref{lem:kernel}. Next,
$e_i\le\sum_{j\ge0}k_{i-j}(|f_j|^2+|g_j|^2)$. For $i<0$ use
$k_{i-j}\le q^{j-i}/s$. For $i\ge0$, the bound
$(j+1)k_{i-j}=O(i+1)$, uniform in $j\ge0$, and~\eqref{eq:norm} give
$e_i=O(i+1)$. Finally
$\sum_{i\ge0}k_{i-j}/(i+1)^2=O(1/(j+1))$, as one sees by splitting the
sum at $i=j/2$, so the last assertion also follows from~\eqref{eq:norm}.
\end{proof}

These bounds justify every rearrangement of series below: in each of
them the entries of $E$ or $D$ grow at most linearly and are multiplied
by coefficients decaying geometrically.

\section{Inverting the annular convolution}\label{sec:inversion}

For $y>0$ and $|w|<1/q$ let
\[
 A_y(w)=\prod_{j\ge0}\frac{1+yq^j w}{1-q^{j+1}w},\qquad
 A=A_s,\quad B=A_t,\quad
 \kappa=\frac1{A(1)B(1)} .
\]
Write $A_j$ and $B_j$ for the Taylor coefficients of $A$ and $B$, and
$a_j$ and $d_j$ for those of $1/A$ and $1/B$. Since $s,t<1$, all four
series have radius of convergence greater than one. Set
$a_j=d_j=B_j=0$ for $j<0$. The identity
$(1-qw)A_y(w)=(1+yw)A_y(qw)$ gives
\begin{equation}\label{eq:ratios}
 \frac{B_j}{B_{j-1}}=\frac{q+t q^{j-1}}{1-q^j},\qquad
 \frac{a_j}{a_{j-1}}=-\frac{s+q^j}{1-q^j},\qquad
 \frac{d_j}{d_{j-1}}=-\frac{t+q^j}{1-q^j}\qquad(j\ge1).
\end{equation}
Since $q/t=s$ and $q/s=t$, it follows that
\begin{equation}\label{eq:dmono}
 \frac{d_j}{(-t)^j}=\prod_{p=1}^j\frac{1+sq^{p-1}}{1-q^p}
 \ \uparrow\ A(1),\qquad
 \frac{a_j}{(-s)^j}=\prod_{p=1}^j\frac{1+tq^{p-1}}{1-q^p}
 \ \uparrow\ B(1).
\end{equation}

\begin{lemma}\label{lem:factor}
For $q<|w|<1$,
\begin{equation}\label{eq:factor}
 \sum_{i\in\Z}(k_i-k_{i-1})w^i=\kappa A(w)B(1/w).
\end{equation}
\end{lemma}

\begin{proof}
Put $\Theta(w)=(1-w)\prod_{j\ge1}(1-q^jw)(1-q^j/w)$, so that
$\Theta(qw)=-\Theta(w)/w$. The meromorphic function
$K(w)=\kappa\Theta(-sw)/\Theta(w)$ on $\C\setminus\{0\}$ satisfies
$K(qw)=-K(w)/s$ and $(1-w)K(w)=\kappa A(w)B(1/w)$, because $tq^j=q^{j+1}/s$.
In particular $K$ has residue $-1$ at $w=1$. Let $h_i$ be its
Laurent coefficients on $q<|w|<1$. By the functional equation its
coefficients on $1<|w|<1/q$ are $-sq^ih_i$. The two Laurent expansions
differ by the principal part at the simple pole $w=1$, so
$-sq^ih_i-h_i=-1$. Thus $h_i=k_i$, and multiplying by $1-w$
gives~\eqref{eq:factor}.
\end{proof}

\begin{proposition}\label{prop:inversion}
Let $\ell\ge0$. For $i\ge0$ and $h\ge1$,
\begin{equation}\label{eq:inversion}
 \begin{aligned}
 \kappa D_{i,i+\ell}
 &=\sum_{j\ge0}\alpha_i(j)E_{j,j+\ell},
 &\alpha_i(j)&=\sum_{p=0}^{i}(a_p-a_{p-1})d_{j+p-i},\\
 E_{-h,-h+\ell}
 &=\sum_{j\ge0}\beta_h(j)E_{j,j+\ell},
 &\beta_h(j)&=-\sum_{p=0}^{h-1} B_p d_{j+h-p}.
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Abbreviate $E_i=E_{i,i+\ell}$ and $D_i=D_{i,i+\ell}$ for $i\in\Z$, so
that $E_i=\sum_ak_aD_{i-a}$, and put
\[
 U_i=\sum_{j\ge0}d_j E_{i+j},\qquad
 V_i=\sum_{j\ge0} A_j D_{i-j}.
\]
By~\eqref{eq:factor},
$E_i-E_{i-1}=\kappa\sum_{j\ge0}B_jV_{i+j}$. Convolving with $d$ and
using $\sum_{j+m=n}d_jB_m=[n=0]$ gives
$U_i-U_{i-1}=\kappa V_i$. For $i<0$ we have $V_i=0$, and
$U_i\to0$ as $i\to-\infty$ by Lemma~\ref{lem:growth}. Hence $U_i=0$
for $i<0$.

Since $D=(1/A)*V$, we get
$\kappa D_i=\sum_{p=0}^{i}(a_p-a_{p-1})U_{i-p}$ for $i\ge0$, and
inserting the definition of $U$ gives the first identity. Conversely
$E_i=\sum_{p\ge0}B_pU_{i+p}$, so
$E_{-h}=\sum_{p\ge h}B_pU_{p-h}
=\sum_{j\ge0}E_j\sum_{p\ge h}B_pd_{j+h-p}$. The full sum
$\sum_{p\ge0}B_pd_{j+h-p}$ vanishes because $j+h\ge1$, which gives the
second identity.
\end{proof}

\begin{proposition}\label{prop:weights}
The norm difference satisfies
\begin{equation}\label{eq:weights}
 \kappa\Delta=\sum_{i\ge0}\phi_i e_i,\qquad
 \phi_i=\sum_{j=0}^i d_j\eta_{i-j},\qquad
 \eta_i=\sum_{p\ge0}\frac{a_p}{(i+p+1)(i+p+2)}
 =\int_0^1\frac{x^i(1-x)}{A(x)}\,dx .
\end{equation}
\end{proposition}

\begin{proof}
With $\ell=0$ in the proof of Proposition~\ref{prop:inversion},
$\kappa\sum_{j=0}^iD_{jj}=\sum_{p=0}^ia_pU_{i-p}$. Summation by parts
in~\eqref{eq:norm} gives
$\Delta=\sum_{i\ge0}\big(\sum_{j\le i}D_{jj}\big)/((i+1)(i+2))$.
Insert the previous identity and rearrange: the left side converges
absolutely by~\eqref{eq:norm}, and on the right
$\sum_{i\ge0}|U_i|/(i+1)^2<\infty$ by Lemma~\ref{lem:growth}, the
decay of $d_j$ and $(i+j+1)\le(j+1)(i+1)$. This gives
$\kappa\Delta=\sum_iU_i\eta_i$, and inserting the definition of $U$
gives~\eqref{eq:weights}. The integral formula follows by integrating
the Taylor series of $1/A$.
\end{proof}

\section{Finitely many quantities}\label{sec:finite}

From now on
\[
 r=\frac{77}{125},\qquad s=\frac{21}{25},\qquad
 n=18,\qquad L=10,\qquad \lambda=2\cdot10^{-9},\qquad \epsilon=10^{-8}.
\]
All terminating decimals denote exact rationals. Thus $q=0.379456$ and
$t=0.45173\ldots$. We use the following property of the weights
in~\eqref{eq:weights}, proved in Section~\ref{sec:verification}.

\begin{lemma}\label{lem:radial}
$\phi_n>0$, and
$\phi_i>\phi_nt^{i-n}+\lambda/(i+1)^2$ for every $i>n$.
\end{lemma}

For $0\le\ell\le L$ define
\[
 x_\ell=\sum_{j\ge0}(-t)^j E_{n-\ell+j,\,n+j},\qquad
 z=\sum_{j\ge0}t^j e_{n+j},\qquad u_\pm=\frac{z\pm x_0}2 ,
\]
and, for $1\le\ell\le L$,
\[
 p_\ell=\sum_{j=0}^{\ell-1} t^j e_{n-\ell+j}+t^\ell z .
\]
Since $|x_0|\le z$, the real column
\[
 y=(e_0,\ldots,e_{n-1},u_+,u_-)^{\mathsf T}
\]
has nonnegative entries. Let $Y$ be their sum, put
$\delta=(\phi_0,\ldots,\phi_{n-1},\phi_n,\phi_n)^{\mathsf T}$, and
define the complex columns
\[
 v_\ell=(E_{0,\ell},E_{1,1+\ell},\ldots,E_{n-\ell-1,n-1},
             x_\ell)^{\mathsf T}\quad(1\le\ell\le L),\qquad v_0=y.
\]
By Proposition~\ref{prop:weights} and Lemma~\ref{lem:radial}, since
$z=u_++u_-$,
\begin{equation}\label{eq:delta}
 \kappa\Delta\ge \delta^{\mathsf T}y+
       \lambda\sum_{i>n}\frac{e_i}{(i+1)^2}.
\end{equation}

\begin{lemma}\label{lem:bounds}
For $1\le\ell\le L$ we have $|x_\ell|^2\le zp_\ell$. For
$0\le\ell\le L$ and $k=n-\ell$,
\begin{equation}\label{eq:l1}
 \sum_{0\le j<k}|E_{j,j+\ell}|
 +\sum_{j\ge0}t^j |E_{k+j,n+j}|\le Y.
\end{equation}
\end{lemma}

\begin{proof}
Note that $p_\ell=\sum_{j\ge0}t^je_{n-\ell+j}$. The first inequality
follows from $|E_{ij}|\le\sqrt{e_ie_j}$ and Cauchy--Schwarz. For the
second, bound $|E_{ij}|\le(e_i+e_j)/2$. The resulting two sums of
diagonal entries are
$\sum_{j<k}e_j+\sum_{j\ge0}t^je_{k+j}$ and
$\sum_{\ell\le j<n}e_j+z$, and each is at most
$\sum_{j<n}e_j+z=Y$ because $t<1$.
\end{proof}

\subsection{Compressed rows}\label{ss:rows}
The certificate uses the following entries at lag $\ell$: the entries
$\kappa D_{i,i+\ell}$ with $i\ge0$ and $i+\ell\le L$, the entries
$E_{-h,-h+\ell}$ with $1\le h\le 11$, and the entries $E_{i,i+\ell}$
with $0\le i<n-\ell$. Fix $\ell$, put $k=n-\ell$, and consider the
column
\[
 b_j=(-t)^{\max(0,j-k)}E_{j,j+\ell}\qquad(j\ge0).
\]
Then $\sum_j|b_j|\le Y$ by~\eqref{eq:l1} and $\sum_{j\ge k}b_j=x_\ell$.
Each entry $X$ above is a linear form $X=\sum_{j\ge0}P_X(j)b_j$: for
$X=E_{i,i+\ell}$ with $i<k$ take $P_X(j)=[j=i]$, and otherwise
Proposition~\ref{prop:inversion} writes $X=\sum_jc_jE_{j,j+\ell}$ and
we take
\begin{equation}\label{eq:row}
 P_X(j)=\frac{c_j}{(-t)^{\max(0,j-k)}} .
\end{equation}
We call $P_X$ the \emph{row} of $X$ and define the
\emph{compressed entry}
\begin{equation}\label{eq:compressed}
 \widehat X=\sum_{j\ge0}P_X(\min(j,k))\,b_j
 =\sum_{j=0}^{k-1}P_X(j)E_{j,j+\ell}+P_X(k)\,x_\ell ,
\end{equation}
a linear form in $v_\ell$. Direct entries are unchanged:
$\widehat X=X$ for $X=E_{i,i+\ell}$, $i<k$.

\begin{lemma}\label{lem:rows}
Every row is bounded. More precisely, write the coefficients of a row
from~\eqref{eq:inversion} as $c_j=\sum_\theta w_\theta d_{j+\theta}$
with finitely many shifts $\theta$, and let $J=k+18$. Then
$k+\theta\ge0$ for every shift, and for every $j\ge J$,
\begin{equation}\label{eq:late}
 P_X(j)\ \in\ \sum_\theta w_\theta(-t)^{k+\theta}
   \left[\frac{|d_{J+\theta}|}{t^{J+\theta}},\,A(1)\right].
\end{equation}
\end{lemma}

\begin{proof}
For $\alpha_i$ the shifts are $\theta=p-i\ge-i$, and
$k+\theta\ge n-\ell-i\ge n-L>0$. For $\beta_h$ the shifts $h-p$ are
positive. For $j\ge J$,
$P_X(j)=\sum_\theta w_\theta(-t)^{k+\theta}\,
d_{j+\theta}/(-t)^{j+\theta}$, and~\eqref{eq:dmono} places each
quotient in the stated interval.
\end{proof}

\section{A quadratic certificate}\label{sec:certificate}

For real symmetric $S$ and Hermitian $Q$ of the same size put
$\pair SQ=\sum_{i,j}S_{ij}\Re Q_{ij}=\tr(SQ)$. It is nonnegative when
both matrices are positive semidefinite. A \emph{certificate} consists
of a column $\xi\in\mathbb R^{n+2}$ with $0<\xi_i<0.7$, numbers
$\gamma_1,\ldots,\gamma_L>0$, a real symmetric matrix $Z$ of size
$n+2$, real symmetric positive definite matrices $\Omega_h$ of size
$\lceil h/2\rceil$ for $1\le h\le L$, and real symmetric positive
definite matrices $\Psi_{h,I}$ on finitely many pairs $(h,I)$, where
$I$ is an interval of at most $L+1$ consecutive integers with
$I\subseteq[-11,n-1]$ and $h-I\subseteq[-11,n-1]$. Consider the real
number
\begin{equation}\label{eq:L}
 \cL=(\xi^{\mathsf T}y)(\delta^{\mathsf T}y)
   +\sum_{h=1}^L\pair{\Omega_h}{\cW_h(\kappa D)}
   -\sum_{(h,I)}\pair{\Psi_{h,I}}{\cT_{h,I}(E)}
   -\sum_{\ell=1}^L\gamma_\ell\big(zp_\ell-|x_\ell|^2\big).
\end{equation}
By Lemmas~\ref{lem:exterior}, \ref{lem:kernel} and~\ref{lem:bounds}, the
last three terms are nonpositive, so
\begin{equation}\label{eq:Lupper}
 \cL\le(\xi^{\mathsf T}y)(\delta^{\mathsf T}y).
\end{equation}

\subsection{The compressed form}
Each product in the two matrix pairings of~\eqref{eq:L} has the form
$\Re(X\overline{X'})$ for two entries $X,X'$ from Section~\ref{ss:rows}
at the same lag, using $D_{ji}=\overline{D_{ij}}$ and
$E_{ji}=\overline{E_{ij}}$ (Table~\ref{tab:pairs}). Let $\cL_0$ be
$\cL$ with every such $X$ replaced by its compressed entry $\widehat X$.
Collect the products at lag $\ell$ in a real matrix $G_\ell$, indexed
by the entries used at that lag, and stack their rows in a matrix $P$
with columns indexed by $j\ge0$. The contribution of lag $\ell$ to the
two pairings is then $\sum_{i,j}H^{(\ell)}_{ij}\Re(b_i\overline{b_j})$
with
\[
 H^{(\ell)}=\tfrac12 P^{\mathsf T}(G_\ell+G_\ell^{\mathsf T})P ,
\]
and its contribution to $\cL_0$ is the same sum with $H^{(\ell)}_{ij}$
replaced by $H^{(\ell)}_{\min(i,k),\min(j,k)}$. The series converge
absolutely by Lemma~\ref{lem:rows} and $\sum_j|b_j|\le Y$.

\begin{lemma}\label{lem:compression}
$|\cL-\cL_0|\le\rho Y^2$ with
\begin{equation}\label{eq:rho}
 \rho=\sum_{\ell=0}^{L}\ \sup_{i\ge0,\ j>n-\ell}
 \big|H^{(\ell)}_{ij}-H^{(\ell)}_{\min(i,n-\ell),\,n-\ell}\big| .
\end{equation}
\end{lemma}

\begin{proof}
At lag $\ell$ the difference is
$\sum_{i,j}\big(H_{ij}-H_{\min(i,k),\min(j,k)}\big)\Re(b_i\overline{b_j})$.
The coefficient vanishes unless an index exceeds $k$, and by symmetry
we may take it to be $j$. Bound the coefficients by their supremum and
use $\sum_j|b_j|\le Y$.
\end{proof}

The compressed form $\cL_0$ is a real quadratic form in the finite
columns $y=v_0$ and $v_1,\ldots,v_L$, in which each term involves a
single lag. Its coefficients are explicit. Let $M$ be the
$(n+1)\times(n+2)$ matrix with $My=(e_0,\ldots,e_{n-1},x_0)^{\mathsf T}$,
using $x_0=u_+-u_-$. Let $\pi_\ell$ and $\zeta$ be the coefficient
columns of $p_\ell$ and $z$ as linear forms in $y$, let $\mathbf 1_{k}$
be the matrix of size $k+1$ whose only nonzero entry is a $1$ in position
$(k,k)$, write $H^{(\ell)}_{\le k}$ for the
section of $H^{(\ell)}$ on the indices $0,\ldots,k$, and let
$\mathrm{sym}(X)=(X+X^{\mathsf T})/2$. Define the \emph{residual
matrices}
\begin{equation}\label{eq:residual}
 \begin{aligned}
 R_0&=\mathrm{sym}(\xi\delta^{\mathsf T})-Z
      -\sum_{\ell=1}^L\gamma_\ell\,\mathrm{sym}(\pi_\ell\zeta^{\mathsf T})
      +M^{\mathsf T}H^{(0)}_{\le n}M,\\
 R_\ell&=H^{(\ell)}_{\le n-\ell}+\gamma_\ell\mathbf 1_{n-\ell}
 \qquad(1\le\ell\le L).
 \end{aligned}
\end{equation}
Then, since the $R_\ell$ are real symmetric,
\begin{equation}\label{eq:identity}
 \cL_0=y^{\mathsf T}Zy+\sum_{\ell=0}^L v_\ell^*R_\ell v_\ell .
\end{equation}

\begin{proposition}[computer-assisted]\label{prop:certificate}
The table described in Section~\ref{sec:verification} is a certificate
with $Z_{ij}>\epsilon$ for all $i,j$, with positive definite residual
matrices $R_0,\ldots,R_L$, and with $\rho<8.56\cdot10^{-9}$. In
particular $\rho+0.7\lambda<\epsilon$.
\end{proposition}

\begin{theorem}\label{thm:admissible}
If $|f|\le|g|$ on $77/125<|z|<1$, then
\begin{equation}\label{eq:main}
 \kappa\Delta\ge \lambda\sum_{i\ge0}\frac{e_i}{(i+1)^2}.
\end{equation}
In particular the radius $77/125$ is admissible.
\end{theorem}

\begin{proof}
Use the certificate of Proposition~\ref{prop:certificate}. Suppose
first $Y>0$. Since $y$ has nonnegative entries and $Z$ has entries
greater than $\epsilon$, \eqref{eq:identity} gives
$\cL_0\ge y^{\mathsf T}Zy\ge\epsilon Y^2$, and
Lemma~\ref{lem:compression} gives $\cL\ge(\epsilon-\rho)Y^2>0.7\lambda Y^2$.
By~\eqref{eq:Lupper} and $0<\xi^{\mathsf T}y\le0.7Y$ we get
$\delta^{\mathsf T}y>\lambda Y$. This also holds trivially when $Y=0$.
Since $Y\ge\sum_{i=0}^ne_i$, inserting into~\eqref{eq:delta}
gives~\eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Keep $s$ and the table fixed and let $r$ vary, with $q=r^2$ and
$t=q/s$. The products and series of Section~\ref{sec:inversion} converge
locally uniformly in $r$, so the finitely many strict inequalities
checked in Section~\ref{sec:verification} persist near $77/125$. In
particular $d_j/(-t)^j\to A(1)$ locally uniformly in $r$, so the rows
\eqref{eq:row} depend continuously on $r$ in the supremum norm, and so
do the entries of the matrices $H^{(\ell)}$, uniformly in both indices.
This preserves the strict bound on $\rho$ and the positive definiteness
of the residual matrices. Hence the conclusion of
Theorem~\ref{thm:admissible} holds for all $r$ in a neighborhood of
$77/125$, and some radius $R>77/125$ is
admissible.

Now let $|f|\le|g|$ on $77/125<|z|<1$ and choose $u$ with
$77/125<uR<u<1$. The functions $f(uz)$ and $g(uz)$ satisfy the
hypothesis at the radius $R$, so $\int_{|z|<u}(|g|^2-|f|^2)\,dA\ge0$.
On $u<|z|<1$ we have $|g|^2-|f|^2\ge0$. If the integral over this
ring vanished, then $|f|=|g|$ on the ring, and the quotient $f/g$,
holomorphic on the annulus, would be a unimodular constant by the open
mapping theorem. For linearly independent $f,g$ this is excluded, so
$\|g\|^2-\|f\|^2>0$.
\end{proof}

\section{The verification}\label{sec:verification}

The computations use Arb ball arithmetic~\cite{Arb} at $256$ bits
through python-flint~0.9.0. The parameters $r$, $s$, $\lambda$ and
$\epsilon$ and all table entries are exact rationals.

\subsection{The radial weights}
For $x>0$ with $qx<1$ we bound $A_y(x)$ from above by the product of its
first $90$ factors times
$\big((1-yu)(1-qu)\big)^{-1}$, $u=xq^{90}/(1-q)$. Indeed
$\prod(1-\mu_j)\ge1-\sum\mu_j$ for $0\le\mu_j<1$ bounds each
omitted denominator product, and after
$1+\mu_j\le1/(1-\mu_j)$ also the omitted numerator product.
This upper bound for $A(1)$ is the one used in~\eqref{eq:late}.

\begin{proof}[Proof of Lemma~\ref{lem:radial}]
Put $\nu=0.7$ and $N=64$. The program checks $A(1)<10$ and
$B(1/\nu)<10$. Since $B(1)<B(1/\nu)$, \eqref{eq:dmono} gives
$|d_j|\le10t^j$ and $|a_j|\le10s^j$. For $i<N$ it computes $\phi_i$
from~\eqref{eq:weights}, using the recurrences~\eqref{eq:ratios} through
$a_{799}$ and the bound $10s^{800}/(1-s)$ for the rest of each
$\eta_i$. It finds $\phi_n=0.000113808\ldots$ and checks the asserted
inequality for $n<i<N$.

For $i\ge N$ use the integral in~\eqref{eq:weights}:
$\phi_i=\int_0^1x^i\big(\sum_{j=0}^i d_jx^{-j}\big)(1-x)/A(x)\,dx$.
For $\nu\le x\le1$,
\[
 \sum_{j=0}^i d_j x^{-j}
 \ge\frac1{B(1/\nu)}-\frac{10(t/\nu)^{N+1}}{1-t/\nu}>0.05,
\]
and $A(x)<10$, so this part of the integral is at least
$\big(1/((i+1)(i+2))-\nu^i\big)/200$. For $0\le x<\nu$ we use
$A(x)\ge1$ and $\sum_{j=0}^i|d_j|x^{i-j}\le10\nu^i/(1-t/\nu)$. Thus
\[
 (i+1)^2 \phi_i\ge
 \frac{(i+1)/(i+2)-(i+1)^2\nu^i}{200}
 -\frac{10(i+1)^2\nu^i}{1-t/\nu}
 >(i+1)^2 \phi_n t^{i-n}+\lambda .
\]
The program checks the last inequality at $i=N$. It persists for
$i>N$: the left side increases since $\nu((N+2)/(N+1))^2<1$, and the
term $(i+1)^2t^{i-n}$ on the right decreases since $t<\nu$.
\end{proof}

\subsection{The table}
The table has one line for each of $\xi$, $\gamma$ and $Z$, ten lines
for the matrices $\Omega_1,\ldots,\Omega_{10}$ and $209$ lines for the
matrices $\Psi_{h,I}$. Every entry is an integer divided by $10^{15}$,
and matrices are listed by their upper triangles. The program checks
the sizes and index ranges, $0<\xi_i<0.7$, $\gamma_\ell>0$ and
$Z_{ij}>\epsilon$, and it proves that each $\Omega_h$ and each
$\Psi_{h,I}$ is positive definite by symmetric elimination with
positive pivots. The entries were found by numerical semidefinite
optimization; the proof uses only the integers in the table.

Table~\ref{tab:pairs} lists the products contributed by an entry of a
matrix weight. For the entry $(i,j)$ of a weight at total index $h$ put
$a=\min(i,j)$ and $b=\max(i,j)$; both orders of $i,j$ are included.

\begin{table}[htbp]
 \centering
 \caption{Products contributed to the pairings in~\eqref{eq:L}. The
 entry $(i,j)$ of a weight contributes the listed coefficient times
 $\Re(X\overline{X'})$, where $X$ and $X'$ are the entries
 $M_{a',a'+\ell}$ of the listed matrix $M$ at the listed lag, with
 first rows $a'$ as listed.}
 \label{tab:pairs}
 \begin{tabular}{@{}lllll@{}}
 \toprule
 Coefficient of $\Re(X\overline{X'})$ & Matrix & Lag $\ell$ & Row of $X$ & Row of $X'$\\
 \midrule
 $(\Omega_h)_{ij}$  & $\kappa D$ & $b-a$   & $a$ & $h-b$\\
 $-(\Omega_h)_{ij}$ & $\kappa D$ & $h-i-j$ & $i$ & $j$\\
 $-(\Psi_{h,I})_{ij}$ & $E$     & $b-a$   & $a$ & $h-b$\\
 \bottomrule
 \end{tabular}
\end{table}

\subsection{The compression bound}
For each lag the program forms the rows of the entries used: direct
coordinates for $E_{i,i+\ell}$ with $0\le i<k$, the coefficients
$\alpha_i$ for $\kappa D$ and $\beta_h$ for $E$ at negative indices,
normalized as in~\eqref{eq:row}. It computes the columns
$0,\ldots,J-1$ directly and replaces column $J$ by the interval
\eqref{eq:late}, which contains every column from $J$ on. It then
computes $H^{(\ell)}$ in ball arithmetic. In a product of two rows the
interval column is enclosed independently in each factor, also when
both indices are at least $J$. Hence the maximum of
$|H^{(\ell)}_{ij}-H^{(\ell)}_{\min(i,k),k}|$ over $0\le i\le J$ and
$k<j\le J$ bounds the supremum in~\eqref{eq:rho}. Summed over the
eleven lags these maxima give
\[
 \rho\le8.5532\cdot10^{-9}<8.56\cdot10^{-9},\qquad
 \rho+0.7\lambda<10^{-8}=\epsilon .
\]

\subsection{The residual matrices}
The program assembles the matrices~\eqref{eq:residual} from the
sections of $H^{(\ell)}$ computed above and from the vectors of
Section~\ref{sec:finite}, keeping the outer products unsymmetrized, and
proves that the sum of each assembled matrix and its transpose, which
is $2R_\ell$, is positive definite by symmetric elimination in ball
arithmetic with strictly positive pivots. This completes the proof of
Proposition~\ref{prop:certificate}.

\section{The quantitative comparison}\label{sec:quant}

Let $G=(g_i/(i+1))_{i\ge0}$ and $F=(f_i/(i+1))_{i\ge0}$. Radial
integration gives $\|G\|_2=\|g\|_*$, $\|F\|_2=\|f\|_*$ and
$F^*G=\pair gf_*$, since $\int_0^1x^i\log(1/x)\,dx=(i+1)^{-2}$.

\begin{lemma}\label{lem:trace}
Under the hypothesis of Theorem~\ref{thm:quant},
$\|GG^*-FF^*\|_{\mathrm{tr}}\le 1500\,\Delta/\lambda$.
\end{lemma}

\begin{proof}
For $p,j\ge0$ let $M_{pj}$ be the matrix with entries
\[
 (M_{pj})_{ab}=\frac{E_{a-p+j,\,b-p+j}}{(a+1)(b+1)}\quad(a,b\ge p),
\]
and zero elsewhere. It is a diagonally scaled section of $E$, so it is
positive semidefinite, and its trace satisfies
\[
 \sum_{i\ge0}\frac{e_{i+j}}{(i+p+1)^2}
 \le(j+1)^2\sum_{i\ge0}\frac{e_i}{(i+1)^2}=:(j+1)^2S_e .
\]
Gram vectors of $E$, shifted and scaled in the same way, are square
summable by this estimate, which gives a Hilbert--Schmidt factorization
of $M_{pj}$; hence $M_{pj}$ is trace class with trace norm equal to its
trace. Since $(GG^*-FF^*)_{ab}=D_{ab}/((a+1)(b+1))$, the first
identity of~\eqref{eq:inversion} for the entries with $a\le b$, together
with the symmetry of both sides, gives
\[
 \kappa(GG^*-FF^*)=\sum_{p,j\ge0}(a_p-a_{p-1})d_jM_{pj}.
\]
Here $\sum_p|a_p-a_{p-1}|\le2\sum_p|a_p|$, and the program checks
\[
 2\Big(\sum_{p\ge0}|a_p|\Big)\Big(\sum_{j\ge0}(j+1)^2|d_j|\Big)
 \le1494.94<1500,
\]
using $a_0,\ldots,a_{799}$ with the tail bound of
Section~\ref{sec:verification} and $d_0,\ldots,d_{63}$ with the majorant
$10(j+1)^2t^j$ beyond, whose successive ratios are at most
$t(66/65)^2<1$. So the series converges absolutely in trace norm, and
\[
 \|GG^*-FF^*\|_{\mathrm{tr}}\le\frac{1500}{\kappa}S_e\le\frac{1500}{\lambda}\Delta
\]
by~\eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
Put $S=\|G\|_2^2+\|F\|_2^2$ and $c=|F^*G|$. The operator $GG^*-FF^*$
has at most two nonzero eigenvalues. Their sum is
$\|G\|_2^2-\|F\|_2^2$ and their product is
$c^2-\|G\|_2^2\|F\|_2^2\le0$, so its trace norm is
$(S^2-4c^2)^{1/2}$. On the other hand
$\|g-uf\|_*^2+\|f-\bar ug\|_*^2=S(1+|u|^2)-4\Re(\bar u\,\pair gf_*)$.
Choosing the phase of $u$ optimally reduces the infimum
in~\eqref{eq:quant} to
\[
 \inf_{0\le x<1}\frac{S(1+x^2)-4cx}{1-x^2}
 =\inf_{v\ge0}\big(S\cosh v-2c\sinh v\big)=\sqrt{S^2-4c^2},
\]
where $x=\tanh(v/2)$ and $S\ge2c$; the last equality also holds when
$S=2c$. Lemma~\ref{lem:trace} and $\lambda/1500>10^{-12}$ complete the
proof.
\end{proof}

The identity $|g-uf|^2-|f-\bar ug|^2=(1-|u|^2)(|g|^2-|f|^2)$ gives the
invariance noted after Theorem~\ref{thm:quant}.

\begin{proposition}\label{prop:sharp}
Let $-1<\alpha<1$ and
$\|h\|_\alpha^2=\int_\D|h|^2(1-|z|^2)^\alpha\,dA$. There is no $C>0$
such that every pair with $|f|\le|g|$ on $77/125<|z|<1$ satisfies
$\|g\|^2-\|f\|^2\ge C\inf_{|u|<1}
(\|g-uf\|_\alpha^2+\|f-\bar ug\|_\alpha^2)/(1-|u|^2)$.
\end{proposition}

\begin{proof}
Take $g=z^m$ and $f=z^{m+1}$ with $m\ge2$. The hypothesis holds on all
of $\D$, and $\|g\|^2-\|f\|^2=1/((m+1)(m+2))$. Since $f$ and $g$ are
orthogonal for the weight, the quotient in the infimum is at least
$\|z^m\|_\alpha^2$. Integrating over
$1/(2m)\le1-|z|^2\le1/m$, where $|z|^{2m}\ge(1-1/m)^m\ge1/4$, gives
$\|z^m\|_\alpha^2\ge c_\alpha m^{-1-\alpha}$ with $c_\alpha>0$
independent of $m$. The ratio of the two sides is $O(m^{\alpha-1})$,
which tends to zero.
\end{proof}

Since $\log(1/x)\ge1-x$, Theorem~\ref{thm:quant} holds with the weight
$1-|z|^2$ in place of $\log(1/|z|^2)$, and the exponent $1$ cannot be
lowered.

\section{Programs and data}\label{sec:repro}
The programs and the table have the archive identifier
\href{https://doi.org/10.5281/zenodo.25928572}{\texttt{10.5281/zenodo.25928572}}.
The program \code{exterior\_check.py} reads the table
\code{exterior\_data.txt} and performs every check of
Section~\ref{sec:verification} and the trace bound of
Lemma~\ref{lem:trace}. A second, separately written program,
\code{independent\_check.py}, repeats the verification. It proves the
positive definiteness of the table matrices exactly from integer leading
principal minors and forms the maximum in the compression bound with
interval operations. Both require Python and python-flint~0.9.0 and run
in about a second. The script \code{verify.sh} runs both programs and
three altered inputs, each of which must be rejected: the radius
$0.6160001$ with the same table (the residual matrix $R_0$ fails a
pivot), a diagonal entry of $Z$ lowered by $10^{-8}$, and the sign of
$\Omega_1$ reversed.

\section*{AI declaration}
The author chose the problem, set the target statement and the standards
of verification, and directed the work, which made substantial use of AI
systems for developing the proofs and code, independent review,
literature search and drafting. The certificate is verified in ball
arithmetic and exact rational arithmetic by two separately written
programs, and can be replayed from the archived code
(Section~\ref{sec:repro}). The author takes full responsibility for the
content of this paper.


\begin{thebibliography}{99}

\bibitem{Du}
G.~Du, \emph{Korenblum's constant, lower bound
$26377557/50000000$}, Lean formalization (2026),
\href{https://github.com/math-optimization-problems/c68a-korenblum-constant/blob/073c11775a3e01ac4216ab690fa23b5cb12dd77b/lower-bound-lean/Solution.lean\#L26-L49}{\texttt{Solution.lean}, revision \texttt{073c117}}.

\bibitem{Eriksson}
L.~Eriksson, \emph{Universal sharp Korenblum radius, quantitative
stability, and single-measure obstructions in radial Fock and weighted
Bergman spaces}, preprint (2026),
\href{https://airr.science/papers/ARR-2026-3W2EB0ER0V9XV8DZ/versions/v1/}{AIRR, version 1},
\href{https://github.com/lluiseriksson/korenblum-fock-bergman-universal/blob/206aee51f3edf3b278eca7a39f678eff59ea4540/paper/paper.tex\#L190-L202}{Theorem~1.5(2)}
and \href{https://github.com/lluiseriksson/korenblum-fock-bergman-universal/blob/206aee51f3edf3b278eca7a39f678eff59ea4540/paper/paper.tex\#L563-L565}{Remark~6.1 on Case~2}.

\bibitem{Hayman}
W.~K.~Hayman, \emph{On a conjecture of Korenblum},
Analysis \textbf{19} (1999), 195--206. \doi{10.1524/anly.1999.19.2.195}.

\bibitem{Houlberg}
A.~Houlberg, \emph{A formally verified lower bound
$211/400\le C_{68}\le 1/\sqrt{2}$ on Korenblum's constant in Lean 4},
version 1.0.1 (2026). \doi{10.5281/zenodo.25549080}.

\bibitem{Hu}
B.~Hu, \emph{Sharp constants for a variant of Korenblum's problem in
the Bergman space $A^2(\mathbb D)$}, preprint (2026),
\href{https://hexagonmath.org/abs/2612.02092v1}{hexagon:2612.02092v1}.

\bibitem{Arb}
F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius
interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017),
1281--1292. \doi{10.1109/TC.2017.2690633}.

\bibitem{Korenblum}
B.~Korenblum, \emph{A maximum principle for the Bergman space},
Publ. Mat. \textbf{35} (1991), 479--486. \doi{10.5565/publmat_35291_12}.

\bibitem{KORZ}
B.~Korenblum, R.~O'Neil, K.~Richards and K.~Zhu, \emph{Totally monotone
functions with applications to the Bergman space}, Trans. Amer. Math.
Soc. \textbf{337} (1993), 795--806.
\doi{10.1090/S0002-9947-1993-1118827-0}.

\bibitem{Sonny}
Sonny, \emph{Sonny's Conjecture \#1 (Weighted Bergman Rigidity of
Wang's Constant): Spectral Crystallization, Re-Entrant Quantization,
Primal-Dual Walls, and Two Open Challenges}, version 1.0 (2026).
\doi{10.5281/zenodo.25340247}.

\bibitem{TaoReg}
T.~Tao and contributors, \emph{Optimization constants in mathematics}, entry 68a,
Korenblum's constant,
\href{https://teorth.github.io/optimizationproblems/constants/68a.html}{\texttt{teorth.github.io/optimizationproblems}}.

\bibitem{Tir1}
N.~Tiruviluamala, \emph{Korenblum constant lower bound:
$C_{68a}\ge105510001/200000000=0.527550005$}, certificate (2026),
\href{https://github.com/theslyprofessor/korenblum-c68a/tree/841d6aa44344bee923a85f5813e4d4988ef68dd0}{revision \texttt{841d6aa}}.

\bibitem{Tir2}
N.~Tiruviluamala, \emph{$C_{68a}$ lower bound certificate:
$527551/1000000=0.527551$}, version 2 (2026),
\href{https://github.com/theslyprofessor/opt-certs-2026-12/tree/059163751e408b5b9ebebb0ce750ddda023480d0/C_68a_v2}{revision \texttt{0591637}}.

\bibitem{Tir3}
N.~Tiruviluamala, \emph{Taylor--Bernstein certificate for Korenblum's
constant $C_{68}\ge5275571/10000000$}, version 3 (2026),
\href{https://github.com/theslyprofessor/opt-certs-2026-12/tree/2c23ad9e8aaf3cea253842fe8b0950d6d6e2f8d3/C_68a_lb_v3}{certificate and verifier, revision \texttt{2c23ad9}}.

\bibitem{Wang06}
C.~Wang, \emph{On Korenblum's maximum principle},
Proc. Amer. Math. Soc. \textbf{134} (2006), 2061--2066.
\doi{10.1090/S0002-9939-06-08311-0}.

\bibitem{Wang08}
C.~Wang, \emph{Domination in the Bergman space and Korenblum's constant},
Integral Equations Operator Theory \textbf{61} (2008), 423--432.
\doi{10.1007/s00020-008-1587-4}.

\bibitem{Wang11}
C.~Wang, \emph{Some results on Korenblum's maximum principle},
J. Math. Anal. Appl. \textbf{373} (2011), 393--398.
\doi{10.1016/j.jmaa.2010.07.052}.

\bibitem{Wang25}
C.~Wang, \emph{A lower bound on Korenblum's constant},
Proc. Amer. Math. Soc. \textbf{153} (2025), 1209--1214.
\doi{10.1090/proc/17112}.

\bibitem{WikMom}
F.~Wikstr\"om, \emph{Moment duality and an improved lower bound for
Korenblum's constant}, Proc. Amer. Math. Soc. (2026), published online.
\doi{10.1090/proc/17970}. \arxiv{2607.17748}.

\bibitem{WikAnn}
F.~Wikstr\"om, \emph{Contractive multipliers on annular Hardy spaces
and Korenblum's constant}, preprint (2026). \arxiv{2611.39110}.

\bibitem{Wright}
D.~Wright, \emph{$C_{68a}$ lower bound: $c_2\ge5275503/10000000=0.5275503$},
certificate (2026),
\href{https://github.com/d3lefts/d3lefts/tree/80b7e53512d28f46d536c2565ca1b516752b4fa1/research/optimization-constants/2026-12-17/68a}{revision \texttt{80b7e53}}.

\bibitem{Xhc}
xhc144 (GitHub user name), \emph{A lower bound $603/1000$ for
Korenblum's constant} (in Chinese), computer-assisted proof candidate,
3 January 2027,
\href{https://github.com/xhc144/math-research/blob/91491c69d5866d408b6dc20cbb66579e4c68acc2/papers/A04/lower/theorem.md}{revision \texttt{91491c6}}.

\end{thebibliography}
\end{document}